\documentclass[aps,prl,10pt,twocolumn,superscriptaddress,longbibliography]{revtex4-2}

\usepackage{graphicx}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor}
\usepackage{microtype}
\usepackage{hyperref}

\definecolor{apsblue}{RGB}{24,58,108}

\hypersetup{
  colorlinks=true,
  linkcolor=apsblue,
  citecolor=apsblue,
  urlcolor=apsblue,
  pdftitle={A Trace of Heat Flattens the Quantum Communication Threshold},
  pdfauthor={Jiaxu Wen}
}

\newtheorem{theorem}{Theorem}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\ran}{ran}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\dist}{dist}
\DeclareMathOperator{\sign}{sign}
\DeclareMathOperator{\Mat}{Mat}

\begin{document}
\makeatletter
\let\frontmatter@footnote@produce\frontmatter@footnote@produce@footnote
\makeatother

\title{A Trace of Heat Flattens the Quantum Communication Threshold}

\author{Jiaxu Wen}
\email{wenjiaxu@mail.ustc.edu.cn}
\affiliation{Laboratory of Spin Magnetic Resonance, School of Physical Sciences, Anhui Province Key Laboratory of Scientific Instrument Development and Application, University of Science and Technology of China, Hefei 230026, China}
\affiliation{Hefei National Research Center for Physical Sciences at the Microscale, University of Science and Technology of China, Hefei 230026, China}

\date{31 December 2026; version 1.4.0}

\begin{abstract}
We prove that an arbitrarily small bath temperature flattens the qubit quantum communication threshold from linear onset to super-polynomial suppression without shifting the critical damping point. For generalized amplitude damping ($g = 1/2 - \varepsilon$, excited population $\nu \in [0,1/2]$), $\exp[-\exp(C/\sqrt{\varepsilon})] \le Q_\nu(\varepsilon) \le P_\nu(\varepsilon) \le C\varepsilon\exp(-c\sqrt{\nu/\varepsilon})$, so the limits of $Q_\nu/\varepsilon$ depend on the order of cooling and approach to threshold. Driven by a Choi-rank jump at antidegradability, this universal law extends to qubit Gaussian channels, directional CHSH distillation, and depolarizing noise.
\end{abstract}

\maketitle

\emph{Introduction.---}A qubit relaxing toward a thermal bath of excited-state population $\nu \in [0,1/2]$ with damping probability $g = 1/2 - \varepsilon$ is the canonical model of noisy quantum transmission~\cite{KSW2020}. With arbitrary joint encodings and no assistance, Yu~\cite{YT} established that the critical damping point for both the unassisted quantum capacity $Q_\nu(\varepsilon)$ and the private classical capacity $P_\nu(\varepsilon)$ is exactly $g = 1/2$ ($\varepsilon = 0$) at every temperature. At zero temperature ($\nu = 0$), the channel is degradable~\cite{DS2005,CRS2008,WP2007} and its capacity turns on linearly in $\varepsilon$. Here we show that the slightest trace of heat fundamentally alters how quantum communication turns on: at every fixed $\nu > 0$, the capacity is strictly positive for all $\varepsilon > 0$, yet smaller than every power of $\varepsilon$.

The physical origin is a Choi-rank jump at the antidegradability boundary (Fig.~\ref{fig:1}). At $\nu = 0$, the generalized amplitude-damping (GAD) channel has Choi rank two; an arbitrarily small thermal population $\nu > 0$ raises the Choi rank to four. At half damping the environment contains a second copy with the receiver's exact marginal together with a coherent label of the bath branch. An observable on that copy reproduces the receiver signal, while a commutator using the bath label changes no signal but reduces the quadratic cost of matching the receiver's optimal relative-entropy score. The bath-branch amplitude cancels identically from the useful cross term and enters the squared cost only as $1/\nu$, losing its inverse precisely at $\nu = 0$.

\begin{figure*}[t]
\centering
\includegraphics[width=\textwidth]{assets/Figure_1.pdf}
\caption{\textbf{Thermal suppression of the capacity onset.} (a) At $g=1/2-\varepsilon$, the cold capacity rises linearly. For fixed $\nu>0$ the capacity is positive for $\varepsilon>0$ but lies below the orange envelope (schematic). Along $T=AE/[k_{\rm B}\ln(1/\varepsilon)]$, the cold slope survives for $0<A<1$ and the onset is superpolynomially suppressed for $A>1$. (b) On the Gaussian boundary $x^2+y^2=1$, the dot marks the half-damping channel. Heating raises its Choi rank from two to four. At $\nu=1/64$, exchanging the parties preserves the CHSH table with score $2+s$, yet interchanges a flat forward rate and a reverse rate above $0.07$ ebits per pair for small $s>0$.}
\label{fig:1}
\end{figure*}

Iterating the two-qubit symmetric extension criterion of Chen \emph{et al.}~\cite{C} twice---first on the Choi state and then on the marginal of the purifying qubit and the second copy---extracts a purely output-space supporting Hamiltonian whose zero-energy space is the exact boundary isometry. This mechanism yields a unified boundary law across all full-rank qubit-to-qubit channels, matching up to constants in the exponent a finite rational filter assisted by a symmetric side channel~\cite{SSW,I}. Beyond thermal and qubit Gaussian channels~\cite{CG}, the same geometry resolves directional entanglement distillation for identical optimal Clauser--Horne--Shimony--Holt (CHSH)~\cite{CHSH1969} tables, sharpens dimension-free weak-CHSH guarantees~\cite{G,GB,DW}, and yields quantitative finite-noise and block-length converses for the isotropic depolarizing channel~\cite{C11,SS,SS2007,Lloyd1997,D,FFC,MF,Y,A,B,K,H} (Table~\ref{tab:summary}).

\begin{table*}[!t]
\caption{Summary of capacity, one-way distillation, and block-length scaling laws. The last entry gives the stronger depolarizing bound of Yan and Gan.}
\label{tab:summary}
\footnotesize
\setlength{\tabcolsep}{3pt}
\renewcommand{\arraystretch}{1.18}
\begin{ruledtabular}
\begin{tabular}{@{}p{104pt}p{134pt}p{115pt}p{130pt}@{}}
Regime / channel family & Unassisted rate ($Q, P, f, q$) & Symmetric-side rate ($Q_{\mathrm{ss}}, f_{\mathrm{ss}}$) & Block / side-dimension threshold \\
\hline
Thermal GAD ($\nu>0$, $g=\tfrac{1}{2}-\varepsilon$) & $e^{-\exp(C/\sqrt{\varepsilon})} \le Q_\nu \le P_\nu \le C\varepsilon e^{-c\sqrt{\nu/\varepsilon}}$ & $\le C\varepsilon e^{-c\sqrt{\nu/\varepsilon}}$ (uniform in $\nu$) & $n_P, n_Q \ge c_\nu/\sqrt{\varepsilon}$ (Thms.~\ref{thm:thermal}, \ref{thm:boundary}) \\
Qubit Gaussian ($h=x^2+y^2-1$) & $e^{-\exp(C/\sqrt{h})} \le Q \le P \le C h e^{-c\sqrt{\nu/h}}$ & $\le C h e^{-c\sqrt{\nu/h}}$ (compact arc) & Cold slope if $\nu\ln(1/\nu)=o(h)$ (Thm.~\ref{thm:thermal}) \\
Full-rank boundary ($J \ge aI$, dist.\ $u$) & $Q \le P \le C u e^{-c/\sqrt{u}}$ & $e^{-C/\sqrt{u}} \le Q_{\mathrm{ss}} \le C u e^{-c/\sqrt{u}}$ & $D_B^{\otimes n} \le D_E^{\otimes n}$ ($n \le c/\sqrt{u}$); $d_+ = \Theta(u^{-1/2})$ \\
Worst-case CHSH ($2+s$, all dim.) & $e^{-\exp(C/\sqrt{s})} \le f(s) \le q(s) \le C s e^{-c/\sqrt{s}}$ & $e^{-C/\sqrt{s}} \le f_{\mathrm{ss}}, q_{\mathrm{ss}} \le C s e^{-c/\sqrt{s}}$ & $d_{\mathrm{worst}}(s) = \Theta(s^{-1/2})$ (Thm.~\ref{thm:bell}) \\
Isotropic depolarizing ($q=\tfrac{1}{4}-\delta$) & $\liminf\sqrt{\delta}\ln(1/Q) \ge c_- = 1.2951\ldots$ & Asymptotic liminf and limsup in $[c_-,c_+]$; Eq.~\eqref{eq:iso-qss} & $n_Q\ge n_P\ge e^{c/\sqrt{\delta}}$ for small $\delta>0$ (Yan and Gan~\cite{YG2026}) \\
\end{tabular}
\end{ruledtabular}
\end{table*}

\emph{Thermal rank transition and qubit Gaussian channels.---}All results hold for independent uses of a memoryless channel $N$ (complement $E = N^c$) or independent copies of a bipartite state; operational rates are in qubits, bits, or ebits per use, while analytical entropies are in nats, and positive constants $c, C$ may vary between displays. Consider the canonical qubit Gaussian channels~\cite{CG,HW2001} acting on Bloch coordinates $(X,Y,Z)$ as
\begin{equation}
  (X,Y,Z) \mapsto \bigl(xX,\, yY,\, pZ + (1-2\nu)w\bigr),
  \label{eq:gaussian-map}
\end{equation}
with $x,y \in (0,1]$, $p = xy$, $w = \sqrt{(1-x^2)(1-y^2)}$, $\nu \in [0,1/2]$, and margin $h = x^2 + y^2 - 1 = p^2 - w^2$. The GAD channel is the slice $x = y = \sqrt{1-g}$ ($g = 1/2 - \varepsilon$, $h = 2\varepsilon$).

\begin{theorem}[Thermal and Qubit Gaussian Rank Transition]
\label{thm:thermal}
On any compact interior arc of $x^2 + y^2 = 1$ ($x,y > 0$), for sufficiently small $h > 0$ and uniformly in $\nu \in [0,1/2]$,
\begin{equation}
  \exp[-\exp(C/\sqrt{h})] \le Q \le P \le 2 Q_{\mathrm{ss}} \le C h\,e^{-c\sqrt{\nu/h}}.
  \label{eq:thm-thermal-main}
\end{equation}
The pure-branch ($\nu = 0$) capacity $Q_0$ satisfies $Q_0 - 2\nu - h_2(\nu) \le Q_\nu \le Q_0$ and turns on linearly with slope
\begin{equation}
  \lim_{h\downarrow 0} \frac{Q_0}{h} = \max_{-1 \le z \le 1} \frac{1-z}{4p_0}\log_2\frac{1+p_0(1+z)}{1-p_0(1+z)} =: L(p_0) > 0
  \label{eq:cold-slope}
\end{equation}
at $p_0 = x_0 y_0 > 0$. On the GAD slice ($h = 2\varepsilon$, $p_0 = 1/2$), the two limits of $Q_\nu/\varepsilon$ do not commute:
\begin{align}
  \lim_{\nu\downarrow 0}\lim_{\varepsilon\downarrow 0}\frac{Q_\nu}{\varepsilon} &= 0, \nonumber\\
  \lim_{\varepsilon\downarrow 0}\lim_{\nu\downarrow 0}\frac{Q_\nu}{\varepsilon} &= \max_{0 \le z \le 1} 2z\log_2\!\left(\frac{2-z}{z}\right) > 0.
  \label{eq:noncommute}
\end{align}
\end{theorem}

The cold slope persists along $\nu\ln(1/\nu) = o(h)$ and vanishes along $\nu/h \to \infty$. For a two-level Gibbs bath of energy gap $E$, $\nu = (1 + e^{E/k_B T})^{-1}$, so along $T = AE/[k_B\ln(1/\varepsilon)]$, every fixed $0 < A < 1$ retains the cold slope while every fixed $A > 1$ suffers super-polynomial suppression. Because $Q_\nu$ and $P_\nu$ vanish for $\varepsilon \le 0$ and are strictly positive for $\varepsilon > 0$~\cite{YT}, flatness here characterizes an actual communication transition rather than an upper bound at a putative threshold.

\emph{General full-rank boundary law.---}Let $J$ be the normalized Choi state of a qubit-to-qubit channel $N$, let $U(\rho) = I/2$ be the maximally mixed replacement channel, and on the non-antidegradable side define $u = \min\{v \in [0,1] : (1-v)N + vU \text{ is antidegradable}\}$, which is equivalent up to constants to $\dist(J,\mathcal{A})$. Let $Q_{\mathrm{ss}}(N)$ be the capacity assisted by free symmetric side channels~\cite{SSW} and $d_+(N)$ the least symmetric-side output dimension yielding positive single-use coherent information.

\begin{theorem}[Full-Rank Antidegradability Boundary Law]
\label{thm:boundary}
For every fixed $a > 0$, uniformly over qubit-to-qubit channels with $J \ge aI$ and sufficiently small $u > 0$,
\begin{align}
  e^{-C/\sqrt{u}} &\le Q_{\mathrm{ss}}(N) \le C u e^{-c/\sqrt{u}}, \label{eq:thm1-qss}\\
  Q(N) &\le P(N) \le 2 Q_{\mathrm{ss}}(N), \label{eq:thm1-qp}\\
  d_+(N) &= \Theta(u^{-1/2}), \label{eq:thm1-dplus}\\
  D(N^{\otimes n}\rho \| N^{\otimes n}\sigma) &\le D(E^{\otimes n}\rho \| E^{\otimes n}\sigma)
  \quad (1 \le n \le c/\sqrt{u}), \label{eq:thm1-block}
\end{align}
where~\eqref{eq:thm1-block} holds for all input state pairs $\rho,\sigma$ (excluding even infinitesimal positive coherent or private information up to $c/\sqrt{u}$ uses).
\end{theorem}

The converse (Appendix~\ref{app:supporting-hamiltonian}) evaluates the relative entropy $D(\alpha\|\beta)$ via a resolvent variational identity in a log-likelihood coordinate $y$. Using the second supporting Hamiltonian from~\cite{C} on the output space $BB'K$ yields a commutator lift whose cross terms carry opposite signs on the left and right costs; differentiating in $y$ reverses one sign so both costs drop across a Fourier bandwidth $\propto \sqrt{\nu/\varepsilon}$ (or $u^{-1/2}$). Outside this window the logistic spectrum is exponentially small, and an exact marginal cancellation controls the mutual-information tail uniformly even as $\nu \downarrow 0$. On compact full-rank regions ($J \ge aI$), a relative tail bound yields~\eqref{eq:thm1-block}, while a linear-pole-count derivative bound for finite logistic sums gives $d_+(N) = \Omega(u^{-1/2})$ (Appendix~\ref{app:filter}).

For achievability (Appendix~\ref{app:filter}), we filter and center the one-passive-qubit equality pair of~\cite[Lemma~4.11]{I} to obtain a uniform Fisher-information gap $\Delta(z) \ge cu - Cz^2$ ($z \in [-1,1]$). A Chebyshev-weighted rational response $R_m(z)$ with $8m$ poles concentrates this gap in $|z| \lesssim 1/m$ at normalization cost $e^{O(m)}$, and an exact two-level Schur-complement curvature reduction yields $Q_{\mathrm{ss}}(N) \ge e^{-C/\sqrt{u}}$ with $O(u^{-1/2})$ side-output dimension.

\emph{Identical Bell tables and weak-CHSH minimax bounds.---}Let $f(s)$ be the infimum of $\min(D_\to, D_\leftarrow)$ over all finite-dimensional bipartite states with CHSH score $\ge 2+s$, and $q(s)$ the infimum of $Q(N)$ over finite-dimensional channels generating CHSH $\ge 2+s$ on one use with a reference. Define $f_{\mathrm{ss}}(s)$, $q_{\mathrm{ss}}(s)$, and $d_{\mathrm{worst}}(s) = \sup d_+(N)$ analogously with free feedback-free symmetric side channels.

\begin{theorem}[Directional Distillation and Weak-CHSH Minimax]
\label{thm:bell}
For sufficiently small $s > 0$,
\begin{align}
  \exp[-\exp(C/\sqrt{s})] &\le f(s) \le q(s) \le C s e^{-c/\sqrt{s}}, \label{eq:thm3-unassisted}\\
  e^{-C/\sqrt{s}} &\le f_{\mathrm{ss}}(s) \le q_{\mathrm{ss}}(s) \le C s e^{-c/\sqrt{s}}, \label{eq:thm3-assisted}
\end{align}
with $d_{\mathrm{worst}}(s) = \Theta(s^{-1/2})$. Moreover: (i)~for positive two-qubit states $\omega = \frac{1}{4}[I + aZI + bIZ + xXX - yYY + (ab+xy)ZZ]$ ($x,y \ge 0$, $|a|,|b| < 1$), $D_\to > 0 \Leftrightarrow x^2+y^2 > 1-a^2$ and $D_\leftarrow > 0 \Leftrightarrow x^2+y^2 > 1-b^2$; on the half-damping slice ($a=0$, $x=y=1/\sqrt{2}$), $D_\to = 0$ while $0 < D_\leftarrow \le C b^2 e^{-c/|b|}$ as $b \to 0$. (ii)~On the thermal Choi slice at $\nu = 1/64$ ($g = 1/2 - \varepsilon$) and its party-exchanged twin, the optimal observables $X,-Y$ and $(X\pm Y)/\sqrt{2}$ yield identical uniform marginals and all sixteen joint probabilities ($2+s = 2\sqrt{2(1-g)}$), yet in the fixed forward direction the first source has $0 < D_\to \le C s e^{-c/\sqrt{s}}$ whereas the swapped source has $D_\to > 0.07$ ebits/pair.
\end{theorem}

The swapped thermal Choi source rules out any polynomial CHSH distillation guarantee and shows that one and the same two-qubit state exhibits a flat forward onset and a nonvanishing reverse rate (distilling one forward pair of Bell overlap $0.9$ on the slow source requires copies growing exponentially in $1/\sqrt{s}$, versus $O(s^{-2})$ copies to estimate $2+s$). For the unassisted lower bound in~\eqref{eq:thm3-unassisted} (Appendix~\ref{app:chsh}), projecting the logarithm of an entire function onto the first angular sine of signed sectors $\beta_t = \pi/2 - t$ reduces the required log-radius for reflected oscillator signals from $O(\ln(1/s)/s)$~\cite{GB} to $O(1/\sqrt{s})$; the polynomial finite-spin transfer of~\cite{GB} and one-way hashing~\cite{DW} preserve this quadratic improvement in the inner exponent. For~\eqref{eq:thm3-assisted}, a complementary transition budget $R_B + R_E \le 1$ in joint Schmidt bases supplies a dimension-free Fisher gap for the Chebyshev filter without invoking~\cite{I}.

\emph{Isotropic depolarizing channel.---}For $\mathcal{D}_q(\rho) = (1-q)\rho + \frac{q}{3}(X\rho X + Y\rho Y + Z\rho Z)$ at $q = 1/4 - \delta$, the unassisted threshold $q_*$ remains open~\cite{C11}, with supported bracket $0.22139222157712458061741315580171 < q_* \le 1/4$ (reproduced in exact integer Pauli arithmetic following~\cite{G,A,Y,H}). Optimizing two zero-signal lifts on the asymmetric cloner dilation~\cite{FFC} via a Riccati equation and matching with the Schur-complement construction yields
\begin{align}
  c_- &\le \liminf_{\delta\downarrow 0}\sqrt{\delta}\,\ln\!\frac{1}{Q_{\mathrm{ss}}(\mathcal{D}_{1/4-\delta})} \nonumber\\
      &\le \limsup_{\delta\downarrow 0}\sqrt{\delta}\,\ln\!\frac{1}{Q_{\mathrm{ss}}(\mathcal{D}_{1/4-\delta})} \le c_+, \label{eq:iso-qss}
\end{align}
with $c_- = (\pi^2/2)\sqrt{27/392} = 1.2951157899\ldots$ and $c_+ = (\pi^2/2)\sqrt{31/448} = 1.2981102813\ldots$ (agreeing within $0.232\%$), and $\liminf_{\delta\downarrow 0}\sqrt{\delta}\ln(1/Q(\mathcal{D}_{1/4-\delta})) \ge c_-$.

The Supplement derives $c_-$ by optimizing the frequency lift (SP1, Secs.~2--4) and $c_+$ by inverting a localized filter (SP1, Secs.~6--8). The latter construction uses a symmetric side channel. SP1, Secs.~5 and 9 give the finite certificates, and SP2, Sec.~10 gives the block argument. For finite noise, exact rational cubic frequency lifts tighten the high-noise converse of Mao and Fang~\cite[Table~4]{MF} by a factor of $18.0$ at $q = 0.24$ (Table~\ref{tab:depol}); delivering even one logical qubit with entanglement fidelity $\ge 0.9$ requires $> 1.286 \times 10^{11}$ uses at $q = 0.249$ and $> 7.04 \times 10^{33}$ uses at $q = 0.2499$ (cf.~\cite{B,K}). Combining the central-frequency slack with the relative tail (Appendix~\ref{app:details}) gives a threshold for the first positive block coherent or private information of any size:
\begin{equation}
  \liminf_{\delta\downarrow 0}\sqrt{\delta}\,n_Q(\delta) \ge \liminf_{\delta\downarrow 0}\sqrt{\delta}\,n_P(\delta) \ge \frac{c_-}{\ln 5}.
  \label{eq:iso-block}
\end{equation}
For this channel, Yan and Gan~\cite{YG2026} prove the stronger unassisted bound $n_Q\ge n_P\ge\exp(c/\sqrt{\delta})$ for some $c>0$ and all sufficiently small $\delta>0$ (their Theorem~9.1, with $\Delta=4\delta/3$). This bound concerns the first positive information, whereas the finite certificates above concern transmission at a prescribed fidelity. With symmetric-side assistance, their Eq.~(1.2) gives the same stretched-exponential scale for $Q_{\mathrm{ss}}$; Eq.~\eqref{eq:iso-qss} bounds both limiting exponents between $c_-$ and $c_+$.

\begin{table}[!t]
\caption{Verified rational cubic upper bounds on $Q_{\mathrm{ss}}(\mathcal{D}_q)$ and $Q(\mathcal{D}_q)$ (qubits/use, rounded up), compared with the convex chord from Mao and Fang~\cite[Table~4]{MF}.}
\label{tab:depol}
\begin{ruledtabular}
\begin{tabular}{rrr}
Total $q$ & Ref.~\cite{MF} chord & This work \\
\hline
0.225  & 0.027095145 & 0.04184 \\
0.230  & 0.021639791 & 0.01618 \\
0.235  & 0.016184437 & 0.004428 \\
0.240  & 0.010729082 & 0.0005952 \\
0.245  & 0.005364541 & 0.000009821 \\
0.249  & 0.001072909 & $2.896 \times 10^{-12}$ \\
0.2499 & 0.000107291 & $5.285 \times 10^{-35}$ \\
\end{tabular}
\end{ruledtabular}
\end{table}

\emph{Discussion.---}Four concrete problems remain open: (i)~closing the gap between the double-exponential lower bound and single-exponential upper bound for unassisted $Q_\nu$, $f(s)$, and $q(s)$; (ii)~locating the exact thermal crossover within the logarithmic window between $\nu\ln(1/\nu) = o(h)$ and $\nu/h \to \infty$; (iii)~determining whether $q_* < 1/4$ or $q_* = 1/4$ for the unassisted depolarizing channel (which requires constraints beyond symmetric-side assistance) and closing the $0.232\%$ exponent gap in~\eqref{eq:iso-qss}; and (iv)~characterizing the degenerate endpoints ($x=0$ or $y=0$) of the qubit Gaussian arc.

\begin{acknowledgments}
We thank the Supercomputing Center of the University of Science and Technology of China for providing both the supercomputing system used for numerical calculations and high-performance AI infrastructure services. The \href{https://zenodo.org/records/25821271/files/Supplement.pdf}{Supplement} and \href{https://doi.org/10.5281/zenodo.25821271}{full source archive} are available on Zenodo. This work is part of the \href{https://github.com/jiaxu-wen/Torchbearer}{Torchbearer project}~\cite{TorchbearerWen2026}.

\emph{AI disclosure.}---GPT-6.3 Astra contributed to all mathematical and physical derivations.
\end{acknowledgments}

\onecolumngrid
\clearpage
\section*{End Matter}
\twocolumngrid
\appendix
\setcounter{secnumdepth}{1}

\section{Second Supporting Hamiltonian and Fourier Tail Bounds}
\label{app:supporting-hamiltonian}

By~\cite{C}, a two-qubit state $J$ on $A'B$ is extendible on $B$ iff $e(J) = \Tr J_B^2 - \Tr J^2 + 4\sqrt{\det J} \ge 0$ (antidegradability for Choi states). For any faithful $L > 0$ at $e(L) = 0$, define half the gradient $H(L) = I \otimes L_B - L + \sqrt{\det L}\,L^{-1}$, which has zero expectation on $L$, nonnegative expectation on every extendible state, positive trace, and is not positive semidefinite. On $DBB'$, $T(L) = H(L)_{DB} + H(L)_{DB'} \ge 0$.

\emph{Kernel dimension and output-space Hamiltonian.---}If a product vector had zero expectation under $H(L)$, local unitaries map it to $|00\rangle$, giving $T(L)|000\rangle = 0$ and $H(L)|00\rangle = 0$. Since projections of product vectors onto the remaining three coordinates are dense in $\mathbb{C}^3$, block positivity would force $H(L) \ge 0$, a contradiction. On the antisymmetric sector of $BB'$, $T(L)$ restricts to $\Tr_B H(L) > 0$; in the triplet basis, the $\{00,11\}$ principal block consists of two strictly positive $2\times 2$ blocks, so $\dim\ker T(L) \le 2$. Any symmetric extension of $J_0 > 0$ ($e(J_0)=0$) is supported in $\ker T(J_0)$ and has rank two (as its marginal $J_0$ has rank four). Purifying it with a qubit $K$ yields a symmetric isometry $V_0 : A \to BB'K$ whose marginal $L = \rho_{KB'}$ shares the spectrum of $J_0 = \rho_{A'B}$ and the same $B'$ marginal, so $e(L) = 0$. Applying the kernel bound on the output spaces gives
\begin{equation}
  T = H(L)_{KB} + H(L)_{KB'} \ge 0, \qquad \ker T = \ran V_0.
  \label{eq:app-second-ham}
\end{equation}
On $E_0 = B'K$, put $A(x) = x_{B'} \otimes I_K$ and $D_0(x) = [A(x), H(L)_{KB'}]$. Since $[A(x), H(L)_{KB}] = 0$ and $TV_0 = 0$,
\begin{align}
  D_0(x)V_0 &= -T A(x)V_0, \quad D_0(x)^\dagger V_0 = T A(x)^\dagger V_0, \nonumber\\
  E_0^* D_0(x) &= 0. \label{eq:app-comm}
\end{align}
The map $Y \otimes v \mapsto A(Y)V_0 v$ from $\Mat_2 \otimes A$ to $BB'K$ is invertible (by Choi rank four of the $B'$ channel) and maps scalars onto $\ker T$. Hence the Gram matrix of $T$ on traceless Pauli directions tensored with $A$ is strictly positive, giving uniformly on $J_0 \ge aI$ and for every $x$ on $B'F$ with $\Tr_{B'}x = 0$:
\begin{equation}
  V_0^\dagger A(x) T A(x)^\dagger V_0 \ge c\,I_A \otimes \Tr_{B'}(xx^\dagger).
  \label{eq:app-gram}
\end{equation}

\emph{Perturbation lifts and singular thermal limit.---}For $N_0 = (1-u)N + uU$, write $V_0|i\rangle = \sum_b |b\rangle M_0|ib\rangle$ ($M_0^\dagger M_0 = 2J_0^{\mathsf{T}}$), set $M = M_0(2J_0^{\mathsf{T}})^{-1/2}(2J^{\mathsf{T}})^{1/2}$, $S = MM_0^{-1} = I + O(u)$, $E(X) = M(X\otimes I)M^\dagger$, and $\mathcal{R}(x) = M^{-\dagger}(x\otimes I/2)M^{-1}$. The lifts $L(x) = A(x) + \mathcal{R}(N^*x - E^*A(x))$ and $D(x) = S^{-\dagger}D_0(x)S^{-1}$ satisfy $E^*L = N^*$ and $E^*D = 0$. With $H_l(x) = \Tr[(I\otimes\rho_F)xx^\dagger]$ and $H_r(x) = \Tr[(I\otimes\sigma_F)x^\dagger x]$, the environment-minus-receiver left cost of $L(x) + dD(x)$ obeys
\begin{equation}
  \Delta_{\mathrm{left}} \le \bigl[Cu - 2c|\Re d| + Cu|d| + C|d|^2\bigr]H_l(x) \quad (\Re d \le 0),
  \label{eq:app-cost}
\end{equation}
and analogously on the right with $H_r(x)$ for $\Re d \ge 0$. For the GAD channel $N_{g,\nu}$ ($g = 1/2 - \varepsilon$, $r = \sqrt{1-g}$, $w = \sqrt{g}$), use the two-branch isometry with amplitudes $\sqrt{1-\nu}, \sqrt{\nu}$ and coherent labels $K \in \{0,1\}$:
\begin{align}
  K=0 &: \; |0\rangle \mapsto |00\rangle,\quad |1\rangle \mapsto r|10\rangle + w|01\rangle, \nonumber\\
  K=1 &: \; |0\rangle \mapsto r|01\rangle + w|10\rangle,\quad |1\rangle \mapsto |11\rangle.
  \label{eq:app-gad-iso}
\end{align}
Transporting $D_0$ at $\nu = 1/2$ to nearby $g$ via $M_g M_{1/2}^{-1}$ gives $D_g$. Setting $S_\nu = I_{B'} \otimes \diag(\sqrt{2(1-\nu)}, \sqrt{2\nu})$, $D = S_\nu^{-1}D_g S_\nu^{-1}$, and $L(x) = A((N_{1-g,\nu}^*)^{-1}N_{g,\nu}^* x)$, $S_\nu$ cancels from both cross terms while the squared term pays $\|S_\nu^{-2}\| = 1/(2\nu)$, replacing $(u, C|d|^2)$ in~\eqref{eq:app-cost} by $(\varepsilon, C|d|^2/\nu)$ with absolute constants.

\emph{Absolute and relative Fourier tails.---}Put $(h,b) = (u,1)$ in the compact case and $(\varepsilon,\nu)$ in~\eqref{eq:app-gad-iso}. For $\alpha = N(\rho)$, $\beta = N(\sigma)$, let $P_y$ solve $\alpha P_y + e^y P_y \beta = \alpha$, $x = \Pi P_y$ (traceless on the qubit), and $\mathcal{M} = \int (H_l(x) + e^y H_r(x))\,dy$. By the resolvent variational identity, $D(\alpha\|\beta) = \int [\Tr(\alpha P_y) - (1+e^y)^{-1}]\,dy$. Lifting the scalar part unchanged and $x$ by $L(x) + D(-\kappa h(\partial_y + 1/4)x)$, Plancherel gives
\begin{equation}
  D_B - D_E \le \int \bigl[-ch + Ch^2(1+\omega^2)/b\bigr]\,d\mu(\omega),
  \label{eq:app-plancherel}
\end{equation}
where $d\mu(\omega) = [H_l(\widehat{x}) + H_r(\widehat{e^{y/2}x})]\frac{d\omega}{2\pi}$, $\widehat{x}(\omega) = \frac{i\pi}{\sinh\pi\omega}\Pi(\alpha^{-i\omega}\beta^{i\omega})$, and $\widehat{e^{y/2}x}(\omega) = \frac{\pi}{\cosh\pi\omega}\Pi(\alpha^{1/2-i\omega}\beta^{-1/2+i\omega})$.

For mutual information ($\rho$ on $RAF_0$, $\sigma = \rho_R \otimes \rho_{AF_0}$, $F = RF_0$), unitarity gives $H_l(U_\omega) = 2$, and $\beta^{-1/2+i\omega}(I_B \otimes \sigma_F)\beta^{-1/2-i\omega}$ acts as identity on $R$, allowing $\alpha$ to be replaced by $\beta$ so $H_r(W_\omega) = 2$ without any $\nu^{-1}$ penalty. Integrating the tail for $|\omega| \ge K = c_0\sqrt{b/h}$ yields $Q_{\mathrm{ss}} \le Ch e^{-c\sqrt{b/h}}$ and $Q \le P \le 2Q_{\mathrm{ss}}$ via~\cite{SSW,D}. On compact full-rank regions ($J \ge aI$), $\alpha \ge 2aI_B\otimes\rho_F$ and $\beta \ge 2aI_B\otimes\sigma_F$; subtracting $I$ before $\Pi$ and expanding in mixed eigenbases bounds both squared norms by $C(1+\omega^2)D_B$, yielding the relative tail
\begin{equation}
  D_B - D_E \le -ch\mathcal{M} + \eta D_B, \qquad \eta = C h e^{-c'/\sqrt{h}}.
  \label{eq:app-rel-tail}
\end{equation}

\section{Finite Blocks, Side Dimension, and Chebyshev Filter}
\label{app:filter}

\emph{Finite-block ordering.---}Let $D_j$ be the relative entropy after replacing $j$ of $n$ receiver outputs by environment outputs. By~\eqref{eq:app-rel-tail}, $D_j \ge (1-\eta)D_{j-1}$. Using the $n$-copy score $P_y$ at every site $i$ with $m = 2a$, each $(n-1)$-site marginal dominates $m^{n-1}I$, giving $\sum_{i=1}^n \mathcal{M}_i \ge m^{n-1}D_0$. Choosing the first site to maximize $\mathcal{M}_i$ gives $D_n \ge (1-\eta)^{n-1}(1 - \eta + ch\,m^{n-1}/n)D_0 \ge D_0$ for $n \le c_1/\sqrt{h}$ with $c_1\log(1/m) < c'$, proving~\eqref{eq:thm1-block}.

\emph{Side-dimension converse.---}For $f(y) = \sum_{j=1}^l c_j/(1+e^y/d_j)$ ($d_j > 0$) and $s \in \{0,1/2\}$ with $g = e^{sy}f \in L^2$, $\widehat{g}(\omega) \propto p(\omega)/\sin(\pi(s-i\omega))$ where $p(\omega) = \sum_j c_j d_j^{s-i\omega}$. Expanding the generating function of $p(t+k)$ with denominator $\prod_j(1 - d_j^{-i}z)$ gives $|p(t+k)| \le l 2^{k+2l}\max_{0\le i < l}|p(t+i)|$; for $k \ge 10l$, division by the sine supplies $Ce^{-\pi k}$, yielding $\|g'\|_2 \le Cl\|g\|_2$. Setting $d = \dim F$ and $Z = P_y - I\otimes P_F$, each entry of $Z$ in mixed $(\alpha, I\otimes\sigma_F)$ or $(I\otimes\rho_F, \beta)$ bases has at most $3d$ logistic poles, giving $\int \omega^2\,d\mu \le C_a d^2\mathcal{M}$. By~\eqref{eq:app-plancherel}, $D_B \le D_E$ whenever $d \le c/\sqrt{u}$. Pure-signal decomposition of a symmetric side isometry reduces coherent information to a Holevo difference with one side output as $F$, proving $d_+(N) = \Omega(u^{-1/2})$.

\emph{Chebyshev filter and Schur-complement curvature.---}Let $I_t(X|\eta) = \Tr(X^\dagger[(1-t)L_\eta + tR_\eta]^{-1}X)$. At a full-rank boundary point $N_0 = \Gamma_G\mathcal{P}\Gamma_{S^{-1/2}}$ ($J_0 \ge a_0 I$), filter and center the pre-normalization equality pair of~\cite[Lemma~4.11]{I} via $c_0 = \Tr[S(\widetilde{\eta}_+ + \widetilde{\eta}_-)]$, $\eta_\pm = \Gamma_{\sqrt{S}}(\widetilde{\eta}_\pm)/c_0$, $K_0 = \Gamma_{\sqrt{S}}(\widetilde{K})/c_0$, and $K = K_0 - (\Tr K_0)(\eta_+ + \eta_-)$. In the passive-qubit basis take $\eta=\operatorname{diag}(\eta_+,\eta_-)$ and let $X$ have zero diagonal and upper and lower blocks $K,K^\dagger$; thus $\Tr_A X=0$. Under $\rho_+ Y + Y\rho_- = 2K_{\mathrm{out}}$, this shifts both Sylvester scores by $-2(\Tr K_0)I$, preserving equal adjoint images. Compactness on $J_0 \ge a_0 I$ ensures $\eta \ge cI$ and a uniformly positive SLD value; convexity on $N_0 = (1-u)N + uU$~\cite[Thm.~4.12]{I} yields $\Delta(z) = I_{(1+z)/2}(NX|N\eta) - I_{(1+z)/2}(EX|E\eta) \ge cu - Cz^2$ ($|z| \le 1$).

For integer $m \ge 1$, take $8m$ nodes $b_j = \pm j/(16m)$ ($1 \le j \le 4m$), $d_j = (1+b_j)/(1-b_j)$, and
\begin{equation}
  R_m(z) = \frac{(1-z^2)^m}{\prod_j (1-b_j z)}\left[\frac{T_{2m+1}(z)}{(2m+1)z}\right]^2 = \sum_j \frac{a_j}{1-b_j z},
  \label{eq:app-cheb}
\end{equation}
where $\sum|a_j| \le e^{Cm}$, $|R_m(z)| \le \min(1, [(2m+1)|z|]^{-2})$, and $R_m(z) \ge c$ for $|z| \le c_0/m$. Set $\Lambda = 256(1+\sum|a_j|)$, $v_j^2 = |(1+d_j)a_j|/\Lambda$, $w_j = \sign(a_j)v_j$, $D_s = \diag(1+s,1,(d_j)) + |0\rangle\langle v| + |v\rangle\langle 0|$, and $\Theta_s = D_s\otimes\eta + u^2(|1\rangle\langle w| + |w\rangle\langle 1|)\otimes X$ ($|s| \le 1/4$). With $F(t) = (1-z)R_m(z)/\Lambda$ ($z = (t-1)/(t+1)$) and $S_s(t) = 1+s+t - \sum v_j^2/(d_j+t) \asymp 1+t$, the Schur-complement curvature identity for $f(s) = S(N\Theta_s) - S(E\Theta_s)$ gives
\begin{equation}
  -f''(s) = 2u^4 \int_0^\infty \frac{|F(t)|^2}{(1+t)S_s(t)^3}\bigl[\Delta(z) + O(u^2)\bigr]\,dt.
  \label{eq:app-schur}
\end{equation}
Taking $m = \lceil C_0/\sqrt{u}\rceil$ makes $-f'' \ge cu^5/(m\Lambda^2)$, where $S$ uses unnormalized inputs. Put $T_s=\Tr\Theta_s$. Use the normalized states $\Theta_s/T_s$ for $s=\pm1/4$ with probabilities $T_s/(2T_0)$. Their average is $\Theta_0/T_0$. Equal output traces cancel the normalization terms in the entropy difference, so the midpoint gap divided by $T_0=O(m)$ gives a Holevo difference $\ge cu^5/(m^2\Lambda^2) \ge e^{-C/\sqrt{u}}$ and $O(m)$ side-output dimension~\cite[Eq.~(26)]{SSW}, proving Theorem~\ref{thm:boundary}.

\section{Angular Projection and Weak-CHSH Transfer}
\label{app:chsh}

\emph{Log-radius $O(1/\sqrt{h})$ for reflected oscillator signals.---}Set $d = h/8$, $\rho_* = h/1000$. We show there exists real $g$ on $[0,R]$ with $\|g\|_2 \le \rho_*$ and $\log R = C/\sqrt{h}$ satisfying
\begin{equation}
  \sup_{z \in \mathbb{R}}\left|\int_0^R g(x) e^{d x^2 - z^2/2 + xz}\,dx - e^{-z^2/2}\right| < \frac{1}{32}.
  \label{eq:app-osc}
\end{equation}
If~\eqref{eq:app-osc} fails, Hahn--Banach separation produces a real measure $\lambda$ of total variation $1$ such that $F(w) = \int e^{-z^2/2 + wz}\,d\lambda(z)$ obeys $|F(w)| \le e^{(\Re w)^2/2}$ and $F(0) \ge \frac{1}{32} + \rho_*\|e^{dx^2}F\|_{L^2[0,R]}$. Put $U(w) = \frac{1}{2}\log(|F(w)|^2 + \zeta^2)$ ($0 < \zeta \le e^{-2R^2}$) and $v(l,\theta) = e^{-2l}U(e^{l+i\theta})$, so $v_{ll} + 4v_l + 4v + v_{\theta\theta} \ge 0$. Smoothing $v$ in $l$ with a fixed density on $[-1,1]$ yields $V$ satisfying on $I = [2\log(1/h)+C_2, \log R - 1]$:
\begin{align}
  \|V\|_{L^1_\theta} + \|V_l\|_{L^1_\theta} &\le C, \qquad V(l,0) \le -\frac{3d}{4}, \nonumber\\
  V(l,\theta) &\le \frac{\cos^2\theta}{2} + \frac{d}{8}.
\end{align}
For signed $|t| \le 1/8$, set $\beta_t = \pi/2 - t$, $k_t = \pi/\beta_t$, $B_t(l) = \int_0^{\beta_t} V(l,\theta)\sin(k_t\theta)\,d\theta$, and $A_t = B_t' + 4B_t$. Integration by parts gives $A_t' \ge (k_t^2 - 4)B_t - k_t[V(l,0) + V(l,\beta_t)]$. Integrating with constant $t$ over $[p,q] \subset I$ yields
\begin{equation}
  A(q) - A(p) \ge (cd - Ct^2)(q-p) + \frac{4t}{\pi}\int_p^q A(l)\,dl - C|t|.
\end{equation}
Choosing $t = \kappa a\,\sign(A)$ on each dyadic band $a \le |A| \le 2a$ ($a = 2^j\sqrt{d}$) bounds its length by $O(a/(d+a^2))$. Summing over both signs and adding $O(\log(1/h))$ forces $\log R \le C_1/\sqrt{h}$, proving~\eqref{eq:app-osc}.

\emph{Unassisted and assisted CHSH transfer.---}For any state with CHSH $\ge 2+s$, the flagged Bell instrument of~\cite[Sec.~3]{GB} produces a qubit-input channel $T$ with even $Z$-parity and observable $Z$ ($\|Z\| \le \sqrt{2}$) obeying $g_0 = \Tr[ZT(|1\rangle\langle 0|)] \ge 1+s/2$ and $a+b = \Tr[T(|0\rangle\langle 0|)(ZZ^\dagger+Z^\dagger Z)] \le 2$. With $h = 2 - 2/(1+s/2)^2 \asymp s$, feeding~\eqref{eq:app-osc} into~\cite[Lemmas~4.1 and~5.1]{GB} with $B_* = (R+1)^2$, $K = \lceil e^{40B_*}\rceil$, $M = \lceil e^{400B_*}\rceil$, continuity~\cite{YT}, and hashing~\cite{DW} yields $f(s) \ge \exp[-\exp(C/\sqrt{s})]$. Deferring receiver operations gives $f(s) \le q(s)$ and $f_{\mathrm{ss}}(s) \le q_{\mathrm{ss}}(s)$.

For~\eqref{eq:thm3-assisted}, write the isometric images of $|0\rangle, |1\rangle$ under $T$ in joint Schmidt bases as $|U\rangle = \sum_i\sqrt{p_i}|ii\rangle$, $|V\rangle = \sum_{i,j}v_{ij}|ij\rangle$. With $C_B = T(|1\rangle\langle 0|)$ and $R_B = \sum_{p_i+p_j>0}|(C_B)_{ij}|^2/(p_i+p_j)$ (and $R_E$ analogously), $R_B + R_E = \sum_{p_i+p_j>0}|v_{ij}|^2 \le 1$, while Cauchy--Schwarz gives $R_B \ge g_0^2/(a+b) \ge (1+s/2)^2/2$. Taking $\eta = [(1-\alpha)|0\rangle\langle 0| + \alpha|1\rangle\langle 1|]\otimes I/2$, $X = |11\rangle\langle 00| + |00\rangle\langle 11|$, $\alpha = s/32$ gives $\Delta(z) \ge cs - Cz^2/(1-z^2)$ independently of dimension. Running~\eqref{eq:app-cheb}--\eqref{eq:app-schur} with perturbation $s^3$ and $m = \lceil C_0/\sqrt{s}\rceil$ controls $(1-z^2)^{-1}$ via $\int_{-1}^1 z^{2j}|R_m(z)|^2(1-z^2)^{-1}\,dz \le C m^{-1-2j}$ ($j=0,1$), yielding $Q_{\mathrm{ss}}(T) \ge e^{-C/\sqrt{s}}$ and $d_{\mathrm{worst}}(s) = \Theta(s^{-1/2})$.

\section{Qubit Gaussian, Bell-Table, and Isotropic Details}
\label{app:details}

\emph{Qubit Gaussian channels.---}For~\eqref{eq:gaussian-map}, $e(J) = -h/2$ and CHSH $= 2\sqrt{1+h}$ for $h > 0$, giving the lower bound in~\eqref{eq:thm-thermal-main}. Ordering $x \ge y$, set $\theta = \arccos x$, $\phi = \arccos y$, $a = (\phi-\theta)/2$, $b = (\phi+\theta)/2$, and replace the $K=0$ branch of~\eqref{eq:app-gad-iso} by $|0\rangle \mapsto \cos a|00\rangle + \sin a|11\rangle$, $|1\rangle \mapsto \cos b|10\rangle + \sin b|01\rangle$ (with its bit flip for $K=1$). This is symmetric at $h = 0$ and has uniformly bounded second-copy inverse on compact interior arcs, yielding~\eqref{eq:thm-thermal-main} for large $\nu/h$. For bounded $\nu/h$, each pure branch is degradable for $h > 0$, so~\cite[Prop.~5, Thm.~6]{SSW} and $Z$-covariance give $Q_0 = \max_{-1\le z\le 1}\{H(w+pz) - H(p+wz)\}$ ($H(t) = h_2((1+t)/2)$), yielding~\eqref{eq:cold-slope} and $Q_0 - 2\nu - h_2(\nu) \le Q_\nu \le Q_0$.

\medskip
\emph{Directional surfaces and identical Bell tables.---}Whitening Alice's marginal on $\omega$ in Theorem~\ref{thm:bell} via $\propto(I+aZ)^{-1/2}$ produces the Choi state of~\eqref{eq:gaussian-map} with $x' = x/\sqrt{1-a^2}$, $y' = y/\sqrt{1-a^2}$, $p' = xy/(1-a^2)$, and $b' = b - ap'$, proving $D_\to > 0 \Leftrightarrow x^2+y^2 > 1-a^2$ (and $D_\leftarrow > 0 \Leftrightarrow x^2+y^2 > 1-b^2$ by symmetry). At $\nu = 1/64$ on the thermal slice ($a=0$, $b=(1-2\nu)g$, $x=y=\sqrt{1-g}$), $X,-Y$ and $(X\pm Y)/\sqrt{2}$ give uniform marginals and correlators $(1,1,1,-1)\sqrt{1-g}/\sqrt{2}$ on both $\omega$ and its party-exchanged twin ($2+s = 2\sqrt{2(1-g)}$, $\varepsilon = s/2 + s^2/8$). The swapped forward rate satisfies $D_\to \ge 1 - S_2(\omega) \ge 1 - h_2(1/4) - h_2(1/64) > 0.07$ ebits/pair by~\cite{DW}.

\emph{Isotropic block threshold.---}For $\mathcal{D}_q$ ($q = 1/4 - \delta$, $t = 2/3 + 4\delta/3$), every $j$-site output lies between $m^j I$ and $M^j I$ with $m = (1-t)/2$, $M = t+m$, $M/m \to 5$. Combining the polynomial central-frequency slack up to $2\pi K = c_2/\sqrt{\delta}$ ($c_2 < c_-$) with the relative tail~\eqref{eq:app-rel-tail} gives $\sum_{i=1}^n \mathcal{M}_i \ge (m^{n-1}/M^n)D_0$, yielding~\eqref{eq:iso-block}.


\begin{thebibliography}{99}
\setlength{\baselineskip}{9.3pt}

\bibitem{KSW2020} S.~Khatri, K.~Sharma, and M.~M.~Wilde, \emph{Information-theoretic aspects of the generalized amplitude-damping channel}, Phys.\ Rev.\ A \textbf{102}, 012401 (2020), [arXiv:1903.07747].

\bibitem{YT} Y.~Yu, \textit{The generalized amplitude-damping channel has positive quantum capacity if and only if the damping is below one half}, Zenodo v1.0 (2026), doi:10.5281/zenodo.25136807.

\bibitem{DS2005} I.~Devetak and P.~W.~Shor, \emph{The capacity of a quantum channel for simultaneous transmission of classical and quantum information}, Commun.\ Math.\ Phys.\ \textbf{256}, 287 (2005), [arXiv:quant-ph/0311131].

\bibitem{CRS2008} T.~S.~Cubitt, M.~B.~Ruskai, and G.~Smith, \emph{The structure of degradable quantum channels}, J.\ Math.\ Phys.\ \textbf{49}, 102104 (2008), [arXiv:0802.1360].

\bibitem{WP2007} M.~M.~Wolf and D.~P\'erez-Garc\'ia, \emph{Quantum capacities of channels with small environment}, Phys.\ Rev.\ A \textbf{75}, 012303 (2007), [arXiv:quant-ph/0607070].

\bibitem{C} J.~Chen, Z.~Ji, D.~Kribs, N.~L\"utkenhaus, and B.~Zeng, \textit{Symmetric Extension of Two-Qubit States}, Phys.\ Rev.\ A \textbf{90}, 032318 (2014), [arXiv:1310.3530v2].

\bibitem{SSW} G.~Smith, J.~A.~Smolin, and A.~Winter, \textit{The quantum capacity with symmetric side channels}, IEEE Trans.\ Inf.\ Theory \textbf{54}, 4208 (2008), [arXiv:quant-ph/0607039v3].

\bibitem{I} S.~Iyer, S.~Ghosal, R.~G.~Ahmed, A.~Meiburg, and G.~Smith, \textit{Symmetric-Side Channels, Fisher Informations and Dimensionality}, [arXiv:2612.21041v1] (2026).

\bibitem{CG} F.~Caruso and V.~Giovannetti, \textit{Qubit quantum channels: A characteristic function approach}, Phys.\ Rev.\ A \textbf{76}, 042331 (2007), [arXiv:0707.4443v2].

\bibitem{CHSH1969} J.~F.~Clauser, M.~A.~Horne, A.~Shimony, and R.~A.~Holt, \emph{Proposed Experiment to Test Local Hidden-Variable Theories}, Phys.\ Rev.\ Lett.\ \textbf{23}, 880 (1969).

\bibitem{G} D.~Goel, \textit{A Universal Quadratic Criterion and Three-Use Witness Prove Positive Depolarizing Capacity and Dimension-Free Distillation}, Zenodo v1.04 (2026), doi:10.5281/zenodo.25162753.

\bibitem{GB} D.~Goel, \textit{Every Strict CHSH Violation Certifies Linear-Rate One-Way Distillation for Memoryless Devices}, Hexagon \textbf{2612.01805v1} (2026), \url{https://hexagonmath.org/pdf/2612.01805v1}.

\bibitem{DW} I.~Devetak and A.~Winter, \textit{Distillation of secret key and entanglement from quantum states}, [arXiv:quant-ph/0306078v1].

\bibitem{C11} Open Quantum Problems, Problem C11, \url{https://openquantumproblems.com/p/C11} (accessed December 16, 2026).

\bibitem{SS} P.~W.~Shor and J.~A.~Smolin, \textit{Quantum Error-Correcting Codes Need Not Completely Reveal the Error Syndrome}, [arXiv:quant-ph/9604006v2].

\bibitem{SS2007} G.~Smith and J.~A.~Smolin, \emph{Degenerate quantum codes for Pauli channels}, Phys.\ Rev.\ Lett.\ \textbf{98}, 030501 (2007), [arXiv:quant-ph/0604107].

\bibitem{Lloyd1997} S.~Lloyd, \emph{Capacity of the noisy quantum channel}, Phys.\ Rev.\ A \textbf{55}, 1613 (1997), [arXiv:quant-ph/9604015].

\bibitem{D} I.~Devetak, \textit{The private classical capacity and quantum capacity of a quantum channel}, [arXiv:quant-ph/0304127v6].

\bibitem{FFC} J.~Fiur\'a\v{s}ek, R.~Filip, and N.~J.~Cerf, \textit{Highly asymmetric quantum cloning in arbitrary dimension}, [arXiv:quant-ph/0505212v1].

\bibitem{MF} H.~Mao and K.~Fang, \textit{The quantum capacity of depolarizing channels: an exact solution in the low-noise regime}, [arXiv:2612.20522v1] (2026).

\bibitem{Y} Y.~Yu, \textit{The qubit depolarizing channel has positive quantum capacity whenever its Bloch contraction exceeds $1/\sqrt{2}$}, Zenodo v1.0 (2026), doi:10.5281/zenodo.25136214.

\bibitem{A} M.~Aharodni, \textit{The Exact Three-Use Quadratic Threshold for the Qubit Depolarizing Channel}, technical note (December 14, 2026), commit \texttt{c396ef6f771e432eb99e3e8458dbebfa7a4c610d}, \url{https://github.com/qqhgdkktu/depolarizing-threshold}.

\bibitem{B} S.~Bhalerao, L.~Lami, F.~Leditzky, D.~Leung, F.~A.~Mele, G.~Smith, and M.~Tomamichel, \textit{Single-letter quantum capacity of low-noise channels}, [arXiv:2612.22841v1] (2026).

\bibitem{K} T.~V.~Kondra, R.~Brinster, H.~Kampermann, D.~Bruss, and N.~Wyderka, \textit{Sharp Quantum Capacity Thresholds: Exponential Strong Converses for Degradable and Antidegradable Channels}, [arXiv:2608.01308v1] (2026).

\bibitem{H} R.~G.~Ahmed, S.~Bhalerao, S.~Lee, F.~Leditzky, D.~Leung, L.~Schaeffer, and G.~Smith, \textit{A depolarizing choir sings in Gaussian harmony}, [arXiv:2609.39747v3] (2026).

\bibitem{YG2026} R.~Yan and T.~Gan, \emph{Quantum transmission near the cloning threshold of the qubit depolarizing channel}, \href{https://hexagonmath.org/abs/2612.06437v1}{Hexagon:2612.06437v1} (2026).

\bibitem{HW2001} A.~S.~Holevo and R.~F.~Werner, \emph{Evaluating capacities of bosonic Gaussian channels}, Phys.\ Rev.\ A \textbf{63}, 032312 (2001), [arXiv:quant-ph/9912067].

\bibitem{TorchbearerWen2026} J.~Wen, M.~Liu, and C.-K.~Duan, \emph{Autonomous theoretical research with persistent memory and blinded verification}, Zenodo, v1.1.0, \href{https://doi.org/10.5281/zenodo.25660333}{doi:10.5281/zenodo.25660333} (2026).
\end{thebibliography}
\end{document}